\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Sections over constant field extensions}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sections over Constant Field Extensions and Local Solubility},
  pdfkeywords={Sections, constant extensions, reduced norms, local-global principle, computability}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\ol}{\overline}
\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Nrd}{Nrd}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Jac}{Jac}
\newcommand{\W}{\mathcal W}
\newcommand{\X}{\mathcal X}
\begin{document}
\title{Sections over Constant Field Extensions\\and Local Solubility}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Fix a projective morphism \(X\to C\) over \(\Q\) to a smooth projective geometrically integral curve. Which number fields \(L\) give a section after base change? Among quadratic fields every computably enumerable set occurs. Among fields of degree at most \(D\), the possible sets are exactly the computably enumerable sets closed under embeddings within that range. For the quadratic case we construct one smooth projective family of elevenfolds mapping to a fixed curve. Each prescribed set is realized by one member. Its ten-dimensional generic fiber has points over every completion of \(L(C)\) and over \(L_v(C)\) for every place \(v\) of every number field \(L\). Over quadratic constants its global points, when they exist, are Zariski dense. The proof uses derivatives of maps to an elliptic curve and a reduced norm equation. Weil restriction gives the same classification over \(\Q(t)\) with a larger dimension.
\end{abstract}



\section{The field of constants as the input}

Let \(C/\Q\) be a smooth projective geometrically integral curve. For a projective morphism \(\pi:X\to C\) over \(\Q\), let \(V\) be its generic fiber over \(K=\Q(C)\). For any number field \(L\) there is a natural bijection
\[
 \{\text{sections of }\pi_L:X_L\to C_L\}
      \ \longleftrightarrow\ V(L(C)).
\]
Indeed, a generic section extends uniquely across each closed point by properness, since the local rings there are discrete valuation rings.

Can one fixed morphism admit sections over \(\Q(i)\) and \(\Q(\sqrt2)\) but none over \(\Q(\sqrt{-2})\)? More generally, how freely can we prescribe the answers as the field varies? We will see that even requiring local points everywhere imposes no additional restriction on the answers for quadratic fields.

Write \(\mathcal D\) for the signed squarefree integers other than \(0,1\). They parametrize the quadratic fields without repetitions. A set is \emph{computably enumerable} (c.e.) if a program lists its elements, allowing repetitions. The empty set is permitted. We distinguish \(L_v(C)\), obtained by completing the constants at a place \(v\) of \(L\), from a completion of \(L(C)\) itself at a nontrivial real-valued absolute value.

The key distinction is visible at a rational point \(Q\) of the curve. With a local parameter \(\tau\), the completed field there is \(L((\tau))\). Over this field a solution can choose a slope at \(Q\) independently of all other points. A section over \(L\) must realize the slopes at all our marked points by the same maps from \(C_L\) to an elliptic curve. Their derivatives will force a single tuple of integers to satisfy a prescribed system of equations.

\Needspace{15\baselineskip}
\begin{theorem}[Quadratic constants]\label{main}
There exist a curve \(C\) as above of genus at least two with a rational point, a nonempty open \(U\subseteq\A^1_\Q\), a smooth projective family \(\X\to U\) of geometrically integral elevenfolds, and a \(U\)-morphism \(\X\to C\times U\) with the following property.

For each c.e.\ set \(S\subseteq\mathcal D\) there is an integer \(s\in U(\Q)\) such that the generic fiber \(V\) of \(\pi_s:X_s\to C\) is a smooth projective geometrically integral tenfold over \(\Q(C)\) satisfying the following assertions.
\begin{enumerate}
\item For every number field \(L\) with \(3\nmid[L:\Q]\),
\begin{equation}\label{profile}
 V(L(C))\ne\varnothing
 \quad\Longleftrightarrow\quad
 \sqrt d\in L\text{ for some }d\in S .
\end{equation}
Whenever nonempty, \(V(L(C))\) is Zariski dense on this domain.
\item For \emph{every} number field \(L\), the variety \(V\) has points over all \(L_v(C)\) and over all completions of \(L(C)\). Every closed fiber of \(\pi_s\) has a point over its residue field.
\end{enumerate}
\end{theorem}

For \(d\in\mathcal D\), the field \(\Q(\sqrt d)\) gives a section exactly when \(d\in S\). Taking \(S=\{-1,2\}\) answers the opening question. For a different example, enumerate the positive primes \(p_n\) in order, and put \(p_n\) in \(S\) precisely when program \(n\) halts on empty input. The resulting \(\pi_s\) is fixed. An algorithm deciding the existence of a section over \(\Q(\sqrt{p_n})\) would solve the halting problem.

\subsection{A bounded-degree classification}

We take number fields up to isomorphism, using monic irreducible polynomials over \(\Z\) as presentations. Factoring over number fields tests embeddings and isomorphisms. A class of fields is \emph{upward closed} in a given domain if, whenever it contains \(F\) and \(F\hookrightarrow L\) with \(L\) in that domain, it also contains \(L\).

\begin{theorem}[Bounded degrees]\label{all}
Fix integers \(D\ge2\) and \(b\ge1\). Let \(p\) be the smallest prime greater than \(D\). There is a family as in Theorem~\ref{main}, now with \(\dim V=p^2+D-1\) and \(\dim X_s=p^2+D\), such that every c.e.\ list \(\W\) of \(b\)-tuples of fields of degrees at most \(D\) is realized by an integer parameter \(s\) depending on the list. For every number field \(L\) with \(p\nmid[L:\Q]\),
\begin{equation}\label{tuple}
 V(L(C))\ne\varnothing
 \quad\Longleftrightarrow\quad
 \exists (F_1,\ldots,F_b)\in\W\quad
 \forall i\in\{1,\ldots,b\}\quad F_i\hookrightarrow L .
\end{equation}
The embeddings may be chosen independently. The density assertion holds on this domain, and the local assertions hold for all number fields as in Theorem~\ref{main}(ii). In both theorems the global criteria and density extend to directed unions of fields in the respective domains.
\end{theorem}

The bound \(D\) applies to the fields on the list. The testing field \(L\) in \eqref{tuple} may have arbitrarily large degree prime to \(p\). In particular all fields of degree at most \(D\) are eligible.

\begin{corollary}\label{classification}
Fix \(D\ge2\). As \(\pi\) ranges over projective morphisms to smooth projective geometrically integral curves over \(\Q\), the sets
\[
 \{L:[L:\Q]\le D,\ \pi_L\text{ admits a section}\}
\]
are exactly the c.e.\ upward closed sets in this domain. All occur in the family of Theorem~\ref{all} with \(b=1\), subject to its local conditions. On quadratic fields alone, all c.e.\ sets occur.
\end{corollary}
\begin{proof}
A section persists under embeddings. To enumerate the fields with a section, run parallel searches in the projective charts of the generic fiber. Fractions of polynomials in coordinates on a nonempty affine open of \(C_L\) enumerate \(L(C)\). Ideal membership tests both nonzero denominators and equality. Conversely take the desired upward closed set itself as the list in Theorem~\ref{all}. A field in the domain then satisfies \eqref{tuple} exactly when it belongs to the set. For the quadratic assertion use Theorem~\ref{main}.
\end{proof}

\subsection{Related work}

Denef \cite[p.~396]{Denef} recovers integers from elliptic curve maps by specialization. Moret-Bailly \cite{MB} and Eisentr\"ager \cite{Eis} study undecidability over fixed function fields. Becher, Daans and Dittmann \cite[Theorem~I]{BDD} give uniform existential definitions with parameters of valuation rings containing the constant field in their setting. Jaswal and Ryan \cite[Corollaries~1.5 and~3.5]{JR} discuss definability of c.e.\ sets of constants and uniform definitions of the constant field. Poonen \cite[Theorem~1.3]{Poonen} realizes the rational points of a prescribed open subset over a fixed number field as the image on points of a regular projective variety.

Two preprints of Ganz are especially relevant. Appendix~D.2 of \cite{Ganz} preserves the points of a given projective scheme over fields of bounded degree, with an option for solubility over all completions of number fields. A finite disjoint union of spectra of fields already represents a finite list of embedding conditions. Passing to a constant family would, however, leave a local obstruction at any rational mark of \(C\) whenever the constant variety has no \(L\)-point, by properness. We allow arbitrary c.e.\ lists and require points also at these horizontal completions.

In \cite[Theorems~A and~B, Sections~10--12]{Quot}, Ganz encodes integer witnesses in global sections over a surface. That construction also uses derivatives of elliptic curve maps and rules out a computable bound on the least successful degree. There the parameter varies and generic sections exist. The obstruction concerns extending them over the surface. Here, after choosing a list, we fix one morphism to a curve. Only the constant field varies, and the obstruction already occurs at the generic point.

\subsection{How the construction works}

Section~\ref{arithmetic} implements multiplication by two sextics with a single integer input per root test. This saves an elliptic coordinate in the quadratic case. Section~\ref{curve} constructs the curve and prescribes derivatives. Section~\ref{norm} gives a reduced norm equation forcing simultaneous vanishing at the marks. Section~\ref{construction} chooses its right hand side, keeps the equation valid on a projective model, and constructs the local solutions. Section~\ref{consequences} gives the rational function field version, the degree obstruction of Corollary~\ref{height}, and the higher-degree root conditions of Corollary~\ref{roots}.

\section{Integer equations with one reading per root test}\label{arithmetic}

An integer reading is an affine integral form in a tuple of integer unknowns. Later, at one marked point of \(C\), we will have only one such reading available per elliptic coordinate. We first show how to avoid reading two integers simultaneously for a multiplication.

For \(A\in\Z\) write \(R_i(A)\) if \(F_i(A,Z)\) has a root in the current field \(L\), where
\begin{align}
 F_0(A,Z)&=Z^6+Z-A,\notag\\
 F_1(A,Z)&=(27A-Z^3-18Z)^2-27Z^2+243 .\label{six}
\end{align}
Both are monic in \(Z\). Here \(L\) is a number field with \(3\nmid[L:\Q]\).

\begin{lemma}\label{sextic}
The two tests have exactly their rational answers on integer inputs. More precisely,
\begin{align*}
 R_0(A)&\Longleftrightarrow A=x^6+x\quad(x\in\Z),\\
 R_1(A)&\Longleftrightarrow A=u^3+2u+v,\quad u^2-3v^2=1\quad(u,v\in\Z).
\end{align*}
All true tests admit integer roots.
\end{lemma}
\begin{proof}
A sextic having a root in \(L\) has an irreducible factor over \(\Q\) of degree \(1,2,4\) or \(5\). Indeed, the degree of a root in \(L\) divides \([L:\Q]\). A factor of degree four or five leaves a complementary factor of degree two or one. Consequently there is always a root of degree at most two, possibly outside \(L\). It suffices to show that any such root is integral and rational.

For \(F_0\), a quadratic root and its conjugate have integral trace \(t\) and nonzero integral norm \(m\). Subtract the equations and divide by the difference of the roots to get
\[
                       t(t^2-m)(t^2-3m)=-1 .
\]
This forces \(t=\pm1\), inconsistent with \(|1-3m|\ge2\). A rational root is integral.

For \(F_1\) take a root of degree at most two, put \(u=Z/3\) and \(v=A-u^3-2u\). The equation is \(u^2-3v^2=1\). If a finite valuation \(w\), normalized to take value one on the rational prime, had \(w(u)<0\), then \(w(v)=3w(u)\) and \(4w(u)=-w(3)\). This is impossible with ramification index at most two. Hence both \(u,v\) are algebraic integers. When \(A=0\), \(u^2\) would solve \(3X(X+2)^2-X+1=0\), a cubic with no rational root among \(\pm1,\pm1/3\), hence irreducible over \(\Q\). By sign symmetry we may now assume \(A>0\).

If \(u\) is real quadratic, both conjugates \(u,u'\) are at least one since \(|v|<|u|/\sqrt3\) and \(A>0\). But
\[
 |u-u'|(u^2+uu'+u'^2+2)=|v-v'|<(u+u')/\sqrt3 ,
\]
contradicting \(|u-u'|\ge1\) by the integral discriminant.

For an imaginary quadratic \(u=x+iy\) we have \(|y|\ge1/2\). The two factors \(\sqrt3v\pm u\) have product \(-1\), so one has modulus at most one and \(|\operatorname{Im} v|\le(|y|+1)/\sqrt3\). Thus \(|\operatorname{Im}(v)/y|\le\sqrt3<2\). Taking imaginary parts gives
\[
                    y^2=3x^2+2+\operatorname{Im}(v)/y>3x^2 .
\]
If \(x=0\), then \(3v^2=-y^2-1<0\), so \(u^3+2u+v\) is purely imaginary, impossible for \(A>0\). Thus \(t=u+\bar u\), \(m=u\bar u\) satisfy \(0<t^2<m\). Norms in the Pell equation give
\[
              m^2<(m+1)^2-t^2=(3v\bar v)^2<(m+1)^2 ,
\]
impossible for an integer square. This proves necessity. For sufficiency take \(Z=x\) or \(Z=3u\), respectively.
\end{proof}

The degree hypothesis matters already here. The polynomial \(F_0(1,Z)\) has no integer root by parity. Modulo two it is \(Z^6+Z+1\), which has no linear factor and is divisible by none of
\[
              Z^2+Z+1,\qquad Z^3+Z+1,\qquad Z^3+Z^2+1.
\]
These exhaust the monic irreducibles of degrees two and three over \(\F_2\). Thus \(F_0(1,Z)\) is irreducible over \(\Q\) and acquires a root over a field of degree six.

\begin{proposition}\label{arith}
Every c.e.\ relation on integer tuples has a definition by existentially quantified integers, affine integral equations and the tests \eqref{six} on individual readings. The same conjunction works for all the indicated \(L\) and their directed unions. Arithmetic witnesses and roots on a positive input may be chosen over \(\Z\).
\end{proposition}
\begin{proof}
\hd{Order}
All values \(x^6+x\) are nonnegative. By Waring's theorem \cite[Section~1.1]{Vaughan}, every nonnegative integer is a sum of a fixed number \(r\) of sixth powers, with zeros allowed. Thus \(a\ge0\) is equivalent to \(2a\) being a sum of \(2r\) values passing \(R_0\), by pairing \(x^6+x\) with \(x^6-x\).

\hd{An adjustable scale}
Require
\begin{equation}\label{scale}
 T\ge100,\qquad B\ge100T,\qquad R_1(B-T),\qquad R_1(B+T).
\end{equation}
For positive outputs \(u>0\) and \(u^3\le u^3+2u+v\le4u^3\). Thus the ratio of the larger to the smaller of the two \(u\)'s is at most \((4\cdot101/99)^{1/3}<2\). Distinct positive Pell coordinates have ratio at least two. Indeed order the units \(u+\sqrt3|v|\) by size. The quotient of the larger by the smaller has integral coefficients, rational part at least two and positive \(\sqrt3\)-coefficient. Multiplication gives the asserted gap. The two \(u\)'s coincide and the signs of \(v\) are opposite. Consequently
\[
           T=|v|,\quad u^2=3T^2+1,\quad B=u^3+2u,\quad T^3<B<10T^3 .
\]
Conversely, writing \(u+v\sqrt3=(2+\sqrt3)^j\) gives solutions of \eqref{scale} with \(T=v\) arbitrarily large. For example, \(j=5\) gives \(u=362\), \(T=209\) and \(B=47\,438\,652\).

\hd{Forcing sixth powers}
For an integer \(X\) require also \(T\ge12|X|\), using two linear inequalities. For \(h=0,\ldots,6\) set \(W_h=T+hX\) and require
\begin{equation}\label{pair}
 A_h\ge B,\qquad R_0(A_h-W_h),\qquad R_0(A_h+W_h).
\end{equation}
Here \(T/2\le W_h\le3T/2\). Let \(m\) be the larger absolute value of the two integer roots. Then \(2m^6\ge A_h>T^3\), so \(m>\sqrt T/2\). If the magnitudes differed, the absolute difference of the outputs would be at least
\[
           m^6-(m-1)^6-2m\ge m^5-2m\ge m^5/2>T^{5/2}/64>3T,
\]
a contradiction. The roots are opposite because their outputs differ. Subtracting the two outputs now gives the roots \(-W_h,W_h\), so \(A_h=W_h^6\). Conversely, \(W_h^6\ge (T/2)^6>10T^3>B\) for \(T\ge100\), so these choices satisfy \eqref{pair}.

The sixth difference \(\sum_{h=0}^6(-1)^h\binom6h A_h=720X^6\) defines the sixth-power graph by an affine equation with right side \(720Y\). The identity
\[
          \sum_{i=0}^4(-1)^i\binom4i(X-2+i)^6=360X^2+120
\]
then defines the square graph. The identity \(2XY=(X+Y)^2-X^2-Y^2\) gives multiplication. The Davis--Putnam--Robinson--Matiyasevich theorem on Diophantine representation \cite{Jones} finishes the construction. To pass between conventions, represent signed inputs by differences of nonnegative integers and impose nonnegativity by the order test above. A finite collection of roots in a directed union occurs at a finite stage, and the integer witnesses already work at every stage.
\end{proof}

The first set in Lemma~\ref{sextic} is even, and the second is odd by reduction of the Pell equation modulo two. Hence the single root predicate for \(F_0F_1\) suffices, by adding an affine parity equation. Conversely the predicate is decidable by rational factorization, so existential conjunctions give precisely c.e.\ relations. Pasten and Vidaux \cite[Theorem~1.4]{PV} derive a definability result for the range of a single univariate polynomial from the uniform bound in their Conjecture~1.3. Our predicate asks for a root of a bivariate polynomial. The argument uses no such bound and works uniformly over all the stated extensions.

\section{A curve realizing simultaneous first derivatives}\label{curve}

We first choose a finite system of tests for a list in Theorem~\ref{all}. Then we build a curve on which these tests can be applied one at a time, with the same integers at every step.

\subsection{The finite system}

Set \(q=D-1\). For each field of degree \(d\ge2\) on the list choose a generator \(\alpha\) of the field over \(\Q\) that is an algebraic integer and replace it by \(d\alpha-\Tr(\alpha)\). The replacement still generates the field and has trace zero. Its minimal polynomial is monic with zero coefficient in degree \(d-1\). For each position of the tuple reserve the polynomials
\begin{equation}\label{slots}
                  Z^d+\sum_{j=0}^{d-2}c_{d,j} Z^j ,
                   \qquad 2\le d\le D .
\end{equation}
Use the minimal polynomial at the active degree and \(Z^d\) in all other slots. Use only \(Z^d\) for the field \(\Q\). A root in \(L\) for each slot is exactly the required set of embeddings.

Take a universal c.e.\ relation on the code \(e\) of a program and the array of all these coefficients. It runs the program, ignores invalid outputs, and lists the arrays obtained from the valid tuples. Allow infinitely many codes for each program by adjoining an ignored integer to its code. Thus each list occurs at infinitely many nonnegative integer parameters. The only equation involving the external parameter \(s\) will be \(e=s\).

For \(q=1\) we have \(p=3\) and use Proposition~\ref{arith} for this relation. For \(q\ge2\), use the integer Diophantine representation theorem directly. Introducing intermediate variables and polarizing squares gives affine equations and \(Y=X^2\), each using at most two readings. The polynomial \eqref{slots} uses at most \(q\) readings and one root variable. Use a separate integer variable for each argument of a root or square test, connected to its assigned value by a separate affine equation. Affine equations may always be written with a nonzero linear part, by adding a fresh variable set to zero in another equation.

Thus the integer unknowns form a vector \(m\in\Z^h\). Each condition uses at most \(q\) affine readings of \(m\), and at most one extra scalar root, allowed to differ from one condition to another. All required roots can be taken to be algebraic integers. If the readings of just \emph{one} condition may be chosen freely, that condition has a rational solution. For a polynomial slot take the coefficients and root zero. For \(F_0\) use \((A,Z)=(0,0)\), and for \(F_1\) use \((3,3)\). For \(Y=X^2\) take both arguments zero. Write an affine equation as one reading equal to zero, so the local value of that reading can be set to zero even for \(e-s=0\). This freedom concerns one row at a time. There need not be a single integer vector satisfying all rows.

\subsection{Prescribing derivatives without gaining extra maps}

\begin{lemma}\label{tangents}
Let \(m_0\ge1\) and let \(v_j\in\Z^{m_0}\) be a finite nonempty list, with repetitions allowed. There exist a non-CM elliptic curve \(E/\Q\) with origin \(O\), a smooth projective geometrically integral curve \(C/\Q\) of genus at least two, maps \(\psi_i:C\to E\) for \(1\le i\le m_0\), a function \(x\in\Q(C)\) and distinct \(Q_j\in C(\Q)\) with these properties.
\begin{enumerate}
\item For some pairwise distinct integers \(a_j\), \(\tau_j=x-a_j\) is a parameter at \(Q_j\). For a fixed rational parameter \(r_E\) at \(O\),
\[
               \psi_i(Q_j)=O,\qquad
               r_E(\psi_i)=(v_j)_i\tau_j+O(\tau_j^2).
\]
\item For every extension \(M/\Q\) all maps \(C_M\to E_M\) are uniquely of the form
\begin{equation}\label{maps}
                  P+\sum_i[n_i]\psi_i,\qquad
                  P\in E(M),\quad n_i\in\Z .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Fix pairwise distinct integers \(a_j\). Choose an elliptic curve with nonintegral rational \(j\)-invariant, hence without complex multiplication. Start with \(E^{m_0}\times\PP^1\), using coordinate \(x\) on the last factor. Blow up the points \((O,\ldots,O,a_j)\). Choose a uniformizer \(r_E\) at \(O\) defined over \(\Q\). On the corresponding exceptional divisors mark the rational points of directions \((v_j,1)\) in the coordinates given by \(r_E\) and \(x-a_j\).

Cut the blowup to a smooth surface \(S\) by \(m_0-1\) successive sufficiently ample general sections through the marks. When \(m_0=1\) no cut is needed. At the marks require the surface to be transverse to the exceptional divisors. These choices are possible by Bertini away from the marks and separation of first jets at them. Smooth ample sections here are geometrically connected. Blowup invariance and integral weak Lefschetz \cite{Voisin} identify \(\Pic^0(S_{\ol\Q})\) with \((E^\vee)^{m_0}\) via the projections. Indeed the cuts down to dimension two induce isomorphisms on integral first homology with its Hodge structure. This gives the integral identification, including the lattice.

\hd{The pencil}On \(S\) take a general pencil in a sufficiently high very ample power through the marked points. Its base is finite and reduced, with independent linear terms of the two generators at each base point. This follows from first jets at the marks and Bertini off them. A general member at each mark is transverse to the corresponding exceptional curve. Every geometric member has at most ordinary nodes as singularities. To see this, at a variable point outside the marks singularity imposes three independent linear conditions and a degenerate quadratic term imposes at least one more. These jet conditions are independent of the marks for a sufficiently high power, by separation of subschemes of bounded length. Varying the point costs two dimensions, so the closure of the bad locus has codimension at least two. A general line misses it. The members are smooth at the base. All the open choices can be made over \(\Q\).

Blowing up the base gives a smooth projective surface \(S'\) over the parameter line with connected geometric fibers and sections. Its fibers are the original members, all reduced and at worst nodal. We may take the genus of the smooth members at least two by adjunction. The projection maps still identify \(\Pic^0(S'_{\ol\Q})\) with \((E^\vee)^{m_0}\).

\hd{Geometric homomorphisms}
Let \(z\) be the parameter of this pencil, \(J_\eta\) its generic Jacobian and \(\Omega=\overline{\Q(z)}\). Over \(\ol\Q\) the pencil gives integral isomorphisms
\[
 \Hom_{\ol\Q}(E,\Pic^0(S'))
 \ \xrightarrow{\ \sim\ }\ \Hom_{\ol\Q(z)}(E,J_\eta)
 \ \xrightarrow{\ \sim\ }\ \Hom_{\Omega}(E,J_\eta).
\]
Here \(\ol\Q(z)\) denotes the rational function field with algebraically closed constants. The first arrow is restriction by \cite[Theorem~4.4.1]{MB}. For the second, the section and semistability conditions in \cite[Section~4.1 and Theorem~4.5.2]{MB} hold. We can use a smooth member as the distinguished fiber, with multiplicity one. Thus all geometric homomorphisms are already defined over \(\ol\Q(z)\).

\hd{Specialization}
Return to the pencil over \(\Q\), restricting to the open parameter set of smooth members. Apply Moret-Bailly's form of Noot's specialization theorem \cite[Theorem~3.3(iii)]{MB} to the constant elliptic curve and the relative Jacobian. On a Hilbert set of \emph{rational} parameters the geometric specialization map
\[
       \Hom_{\Omega}(E,J_\eta)\longrightarrow\Hom_{\ol\Q}(E,\Jac(C))
\]
is injective with finite cokernel. In characteristic zero the cokernel is torsion-free by \cite[Proposition~3.1.1]{MB}, so the map is an isomorphism of lattices. Choose a smooth member \(C\) from this set transverse to the exceptional curves at all marks. The composite is restriction to \(C\) by \cite[Theorem~4.4.1 and diagram~(40)]{MB}.

Dualizing gives the projections as a basis of \(\Hom_{\ol\Q}(\Jac(C),E)\), since \(\operatorname{End}_{\ol\Q}(E)=\Z\). Geometric Hom groups of abelian varieties are unchanged by algebraically closed extension \cite[Section~2.4.3(iii)]{MB}. Subtracting the resulting integer combination from a map over \(M\) leaves a constant, defined over \(M\) by evaluation at a mark. Finally transversality ensures that blowing down sends the tangent line of \(C\) at the mark to the specified direction, with nonzero last coordinate. This proves both assertions.
\end{proof}

\subsection{Reading a common integer vector}

Use \(q\) variable points \(Z_i\in E(L(C))\). They are morphisms \(C_L\to E_L\) by properness. In Lemma~\ref{tangents} use \(m_0=qh+1\) projections, arranged in \(q\) blocks of length \(h\) and one spare projection \(\psi_*\). Every direction chosen below has last entry zero. Require each \(Z_i\) to reduce to \(O\) at every mark. This eliminates the translations in \eqref{maps}. At a mark of direction \(v\), the residue of \(r_E(Z_i)/\tau_j\) is the dot product of \(v\) with the coefficient vector of \(Z_i\), by the linear term of the formal group law.

Use a new mark for each row below, with \(e_{i,l}\) the \(l\)-th basis vector of block \(i\). Write \(u_i\) for the \(i\)-th residue.
\[
\begin{array}{ll}
\toprule
\text{direction} &\text{condition}\\ \midrule
 e_{i,l} & u_k=0\text{ for } k\ne i\\
 e_{1,l}+e_{i,l}\ (i>1) & u_1=u_i\\
 (w_1,\ldots,w_q,0)&\text{one condition with readings }u_i+c_i\\
\bottomrule
\end{array}
\]
The first rows set all off-diagonal blocks to zero. After these equations, the second rows identify all diagonal blocks with a common \(m\). In particular, with \(\psi_{i,l}\) denoting the projection of index \(l\) in block \(i\), the remaining maps have exactly the form
\begin{equation}\label{diag}
  Z_i=\sum_{l=1}^h[m_l]\psi_{i,l}+[n_i]\psi_*,\qquad n_i\in\Z .
\end{equation} In the last row \(w_i\) is the linear part and \(c_i\) the constant of the desired reading. Unused readings may be set to zero. Include an extra mark with direction zero and no condition beyond reduction to \(O\). None of the tests sees the coefficient of \(\psi_*\). Its independent variation in each \(Z_i\) will give density.

One variable \(\xi\in\PP^1(L(C))\) supplies all scalar roots by specialization at their respective marks. Conversely any prescribed finite root values in \(L\) can be interpolated in \(x\). The next step enforces all the marked conditions using a single equation.

\section{A norm equation for simultaneous vanishing}\label{norm}

Fix the odd prime \(p\) of Theorem~\ref{all}. Let \(C,Q_j,\tau_j\) be as above. Choose \(a>0\) prime to \(p\) so large that a rational function \(P\) exists with pole divisor \(a\sum_j Q_j\). Riemann--Roch gives this by avoiding one proper subspace for each mark. Choose a positive integer \(N\) with \(pN>a\).

Choose distinct large primes \(r_1,r_2\equiv1\bmod p\) of good reduction, outside a finite set specified below. Let \(\Delta/\Q\) be the central division algebra of degree \(p\) with invariants \(1/p,-1/p\) at these primes and zero elsewhere. We use the local and global invariant theorems and period-index equality over number fields \cite{GS}. For every number field \(L\) of degree prime to \(p\), \(\Delta_L\) remains division because above each \(r_i\) at least one local degree is prime to \(p\). At a rational mark the minimum coordinate valuation of any nonzero vector in a constant basis gives
\begin{equation}\label{min}
           \operatorname{ord}_{Q_j}\Nrd(z)
              =p\min_l\operatorname{ord}_{Q_j}z_l .
\end{equation}
Indeed, divide by the smallest power of a uniformizer and use anisotropy of the residual norm. In particular \(\Delta_{L(C)}\) is division.

\subsection{The local-global input}

\begin{lemma}\label{hasse}
Let \(L\) be any number field and \(f\in L(C)^\times\). To show that \(f\) is a reduced norm from \(\Delta_{L(C)}\), it suffices, at every finite place \(v\) where \(\Delta_{L_v}\) is nonsplit, to show it is a reduced norm in the completions at the codimension-one points of one regular proper model of \(C_{L_v}\) over the valuation ring.
\end{lemma}
\begin{proof}
Put \(F=L(C)\). Since the degree \(p\) is prime, the reduced norm criterion of Merkurjev--Suslin \cite[Theorem~12.2]{MS} says that \(f\) is a reduced norm if and only if
\[
             \alpha=[\Delta_F]\cup(f)=0
                      \quad\text{in } H^3(F,\mu_p^{\otimes 2}).
\]
Here \([\Delta_F]\) is the \(p\)-torsion Brauer class and \((f)\) is the Kummer class. We apply two injectivity results, both with finite coefficients.

\hd{Over the completed constants}
Let \(v\) be a nonsplit place and \(\mathcal C\) the regular proper model in the hypothesis. The residue characteristic is one of \(r_1,r_2\), hence different from \(p\). The valuation ring of \(L_v\) is henselian with finite residue field. The cohomological Hasse principle for this regular integral surface gives an injection
\[
 H^3(L_v(C),\mu_p^{\otimes2})
   \ \longrightarrow\quad
   \bigoplus_{x\in\mathcal C^{(1)}} H^2(\kappa(x),\mu_p).
\]
Indeed this is the first differential of the Kato complex \cite{Kato}. Its kernel is the degree-two Kato homology, zero by Kerz--Saito \cite[formula~(8.1) and Theorem~8.1(2)]{KS} with \(\Lambda=\Z/p\Z\). The component at \(x\) is the residue and factors through restriction to the completion at \(x\). The local norm hypothesis therefore kills every component, proving \(\alpha|_{L_v(C)}=0\).

\hd{Over the number field}
At all other places the algebra splits, including the archimedean places since \(p\) is odd. The extension \(F/L\) is regular of transcendence degree one. The global injectivity theorem of Kato \cite{Kato}, in the form of \cite[Theorem~0.4]{Jan} with \(d=1\) and \(n=p\), now gives \(\alpha=0\) from its vanishing over all \(L_v(C)\).
\end{proof}

The lemma is about a \emph{fixed} element \(f\). In Section~\ref{construction} the local points of a variety may use different values of \(f\) at different places.

\hd{Horizontal valuations} At a horizontal valuation with residue field a number field or a finite extension of a \(p'\)-adic field (for any prime \(p'\)), units are norms from the constant algebra of odd degree. The residual reduced norm is surjective by the Hasse--Schilling--Maass theorem or the local norm theorem \cite{Reiner}. A solution for a nonzero value lifts by smoothness and Hensel's lemma. Hence every element of valuation divisible by \(p\) is a norm. If the residual algebra splits, so does the completed algebra, by lifting a point of its Severi--Brauer variety.

\subsection{The choice of right hand side}

At each chosen prime \(r\), use a smooth proper model with geometrically integral special fiber. The marks must extend to disjoint sections, the \(\tau_j\) must be parameters there, and \(P\) must have no vertical divisor or other poles. These properties hold outside a finite set. Write
\begin{equation}\label{rhs}
             c=(r_1r_2)^{-1},\qquad
             f(H)=1+P H^{pN}+cH^{2pN}.
\end{equation}

\begin{proposition}\label{criterion}
Suppose \(p\nmid[L:\Q]\) and \(H\in L(C)\) is regular at the marks.
\begin{enumerate}
\item One has \(f(H)\ne0\). If \(f(H)\) is a reduced norm, \(H\) vanishes at every mark.
\item Conversely suppose \(H\) vanishes there. At each \(v\) above \(r=r_i\) with \(p\nmid[L_v:\Q_r]\), assume that for every finite extension \(J/L_v\) of degree prime to \(p\) and every \(Q\in C(J)\) specializing to the \(j\)-th mark, other than the mark itself, \(H\) is regular at \(Q\) and
\begin{equation}\label{disk}
                   w(H(Q))\ge w(\tau_j(Q)),\qquad w(r)=1 .
\end{equation}
Then \(f(H)\) is a reduced norm.
\end{enumerate}
\end{proposition}
\begin{proof}
At a mark where \(H\) is a unit the middle term has order \(-a\) and is the unique pole. This excludes a norm by \eqref{min}. At a mark where \(H\) vanishes, \(f(H)\) has value one because \(pN>a\). Either possibility proves nonvanishing.

For the converse we may assume \(H\ne0\). Apply Lemma~\ref{hasse}. Only the places \(v\) in (ii) matter. Horizontally the marks cause no problem. At any other pole the last term dominates, giving order divisible by \(p\). A horizontal point of degree divisible by \(p\) splits the residual algebra. It remains to rule out a horizontal zero over every \(J\) as in (ii).

At such a zero \(Q\), \(H(Q)\) is finite and nonzero. Put \(z=w(H(Q))\). The valuations of the three terms would be
\begin{equation}\label{three}
                     0,\qquad w(P(Q))+pNz,\qquad -1+2pNz .
\end{equation}
Write \(z=m/e\), where \(e=e(J/\Q_r)\) is prime to \(p\). Equality of the outer terms in \eqref{three} would force \(e=2pNm\), which is impossible. If \(w(P(Q))\ge0\) the middle is strictly larger than their average, taking \(w(0)=+\infty\). Otherwise \(Q\) specializes to a mark. There \(w(P(Q))\ge-a\,w(\tau_j(Q))\), so \eqref{disk} makes the middle term at least \((pN-a)w(\tau_j(Q))>0\). In both cases the minimum is unique.

At the generic point of the special fiber, normalize again by \(w(r)=1\). The value group is \(e(L_v/\Q_r)^{-1}\Z\) since the fiber is reduced, and \(w(P)=0\). The same calculation gives a unique leading term, either one or \(cH^{2pN}\). Both are norms since \(c\) is a reduced norm over \(L_v\). The quotient by the leading term is a principal unit and therefore a \(p\)-th power since \(r\ne p\). This treats the unique vertical component and completes the proof.
\end{proof}

\section{The projective family and its local points}\label{construction}

Use the integer system and the curve of Section~\ref{curve}. In choosing the primes in Section~\ref{norm}, require also that \(E\), its plane model, the parameter \(r_E\) at \(O\), the maps \(\psi_i\), and the function \(x\) have good models near the marked sections. In particular the maps to \(E\) extend there, and \(a_j-a_i\) for \(i\ne j\) are units. All these data are fixed before the two primes are chosen.

\subsection{Making the equations regular at the required points}

Choose an integer \(A\) which is a unit and a non-\(p\)-th power modulo both \(r_i\). Choose another integer \(\delta\) congruent to one at both primes and of valuation one at a third prime. The polynomials \(X^p-A\) and \(X^p-\delta\) are irreducible over \(\Q\), the first by reduction using \(\mu_p\subseteq\F_{r_i}\), the second by Eisenstein. Neither has a root over any \(L\) of degree prime to \(p\) or over \(L(C)\), by regularity of \(L(C)/L\). But \(\delta\) is a \(p\)-th power in both \(\Q_{r_i}\). This difference gives the local points.

Starting with \(B_1(X)=X\), for \(m\) a power of two form \(B_{2m}\) on two blocks of size \(m\) by
\[
                  B_{2m}(X,Y)=B_m(X)^p-A B_m(Y)^p .
\]
For arbitrary length pad by zeros to the next power of two. The resulting forms have degrees \(b_m\) that are powers of \(p\). They vanish only on the zero vector over fields where \(A\) has no \(p\)-th root. The same is true over residue extensions of \(\F_{r_i}\) of degree prime to \(p\).

For a multihomogeneous equation \(G=0\) of degrees \(e_l\) on projective blocks \(Y_l\) of lengths \(m_l\), use the scalar
\begin{equation}\label{normalize}
             [G]=\frac{G^M}{\prod_l B_{m_l}(Y_l)^{Me_l/b_{m_l}}},
                      \qquad M=\max_l b_{m_l}.
\end{equation}
Each \(b_{m_l}\) divides \(M\), so all exponents are integers and the quotient has degree zero in each block. It has the same zero condition wherever the denominators are nonzero. At a valuation with integral coefficients and anisotropic residual forms, scale each block to primitive coordinates. The denominator is then a unit, so this scalar is integral and reduces by the identical formula.

Let \(B=E^q\times\PP^1\) over \(\Q\) and work on \(B_K\) with coordinates \((Z_1,\ldots,Z_q,\xi)\). At mark \(j\) use the projective readings
\[
                       [r_E(Z_i):\tau_j] .
\]
To be precise, if \(r_E(Z_i)=[R_i:S_i]\), the reading is \([R_i:\tau_j S_i]\). This is a morphism to \(\PP^1_K\) since \(r_E:E\to\PP^1\) is a morphism and \(\tau_j\in K^\times\). Take equations for \(Z_i=O\) in the plane models and the assigned condition from the table in Section~\ref{curve}, homogenized separately in the readings and in \(\xi\). Normalize each equation by \eqref{normalize} and combine the scalars by one form \(B_m\), obtaining \(H_j\). The dependence on \(s\) occurs only in a numerator. When \(Z_i\) reduces to \(O\), the reading at its own mark is finite. All polynomial tests are monic in the scalar root, so at a root mark a solution then forces \(\xi\) to be finite as well.

Write \(\ell_j\) for the Lagrange polynomials at the distinct \(a_i\). Choose \(k\) with \(pk\ge\max_j\deg\ell_j\), and put
\begin{align}
 \lambda_j(x)&=\ell_j(x)\left(\frac{a_j^p-A}{x^p-A}\right)^k,\notag\\
 h(\xi)&=\frac{\xi^p-\delta}{\xi^p-A},\qquad
 H=h(\xi)\sum_j\lambda_j(x)H_j .\label{record}
\end{align}
Here \(h(\infty)=1\). Each \(\lambda_j\) is regular at infinity and \(\lambda_j(a_i)\) is the Kronecker delta. The factor \(h\) is a unit at every mark for every \(\xi\in\PP^1(L(C))\) when \(p\nmid[L:\Q]\), as both its numerator and denominator are nonzero on residual projective coordinates. At each mark all \(H_i\) are integral by \eqref{normalize}. Thus \(H\) is regular there, and vanishing at \(Q_j\) is equivalent to all conditions assigned to that mark.

\subsection{The open variety and its points}

With \(f\) as in \eqref{rhs}, on the open of \(B_K\) where the denominators are nonzero and \(f(H)\ne0\), impose the single equation in \(p^2\) affine coordinates
\begin{equation}\label{normeq}
                         \Nrd_\Delta(z)=f(H).
\end{equation}
Denote this variety by \(V_s^\circ\). For rational \(s\) the base open contains all points of \(B\) over \(L(C)\) when \(p\nmid[L:\Q]\), by Proposition~\ref{criterion}(i). It is nonempty also over the generic parameter, by specializing the constant tuple \((O,\ldots,O,0)\) at a rational parameter. After splitting \(\Delta\), multiplication by a diagonal matrix of determinant \(f(H)\) identifies the family over this open with the product with \(\operatorname{SL}_p\). Consequently \(V_s^\circ\) is smooth and geometrically integral of dimension
\[
                         q+1+(p^2-1)=p^2+D-1 .
\]

For the remainder of this subsection, fix an integer \(s\) encoding a program enumerating \(\W\). We prove \eqref{tuple} and density first for \(V_s^\circ\).

\hd{Necessity}
Let \(p\nmid[L:\Q]\). An \(L(C)\)-point forces \(H\) to vanish at every mark by Proposition~\ref{criterion}. Formula \eqref{record} forces reduction to \(O\) and the prescribed equations. By Lemma~\ref{tangents} and the block comparisons these give a single integer vector \(m\). Its code coordinate is \(s\), and the specialized roots belong to \(L\). Proposition~\ref{arith} when \(q=1\), or the integer equations when \(q\ge2\), therefore gives a listed tuple with the required embeddings.

\hd{Sufficiency}
Fix a listed tuple with these embeddings and the corresponding integer witnesses. Take the maps \eqref{diag} with these witnesses and arbitrary integers \(n_i\). Take the finite roots \(\xi_j\) at the root marks as above and put zero at unused marks. For any \(l\in\Z\) set
\begin{equation}\label{interp}
                  \xi=\sum_j\ell_j(x)\xi_j+l\prod_j(x-a_j).
\end{equation}
All \(\xi_j\) are algebraic integers. These choices make \(H\) vanish at all marks.

\hd{The disk estimate}
Fix \(v\) above \(r=r_i\) with \(p\nmid[L_v:\Q_r]\), and let \(R=\OO_{L_v}\). At the reduction of the \(j\)-th marked section the completed local ring of the smooth model is \(R[[\tau_j]]\). Every fixed projection specializes to \(O\) along that section. Addition and inversion in the elliptic formal group give
\[
          r_E(Z_i)\in\tau_j R[[\tau_j]]
\]
for all the integer coefficients in \eqref{diag}, including the freely chosen \(n_i\). Thus division by \(\tau_j\) gives an integral series. The other \(\tau_{j'}\) are units.

The interpolant \eqref{interp} is integral here, since its prescribed values are algebraic integers and the \(a_j-a_{j'}\) are units for \(j'\ne j\). The parameter \(s\) is an integer as well. The denominators in \eqref{record} and in the normalized tests are units on primitive blocks because the residue degree is prime to \(p\). Hence \(H\) belongs to \(R[[\tau_j]]\). Its constant coefficient vanishes in \(L_v\) by the exact conditions at \(Q_j\), so
\[
                       H\in\tau_j R[[\tau_j]] .
\]
Evaluating this convergent series at any point of the disk over \(J\) as in Proposition~\ref{criterion} proves regularity and \eqref{disk}. This proves the required norm assertion by part~(ii) of that proposition.

\hd{Density}
The map \(\psi_*\) is nonconstant by independence in Lemma~\ref{tangents}. No nonzero multiple is constant, so its multiples form an infinite subset of \(E(L(C))\) and hence are Zariski dense. The spare coefficients vary independently, and the choices \eqref{interp} form an infinite set on the line. We have thus found a dense set of base points with soluble norm equation. On each such fiber the rational points are dense. Translation reduces this to the norm-one group, dominated by the map
\[
                     y\longmapsto y^p/\Nrd(y)
                 \qquad (y\in\Delta^\times).
\]
Its differential at one is \(u\mapsto pu-\operatorname{Trd}(u)1\), onto the reduced-trace-zero subspace. Since the source is open in affine space over an infinite field, this proves the assertion. The projection of \(V_s^\circ\) to the base open is smooth, hence open, so these fibers give density in \(V_s^\circ\).

\subsection{Keeping the answer after compactification}

We compactify with the curve and the parameter both present, so that the projections and the norm identity survive specialization. Choose a nonempty open \(C^0\subset C\) where \(P,x\) are regular and all \(\tau_j\) and \(x^p-A\) are units. In particular this open omits the marks. On \(C^0\times\A^1\times B\) the projective readings are morphisms. Let \(\mathcal B^0\) be the open where the denominators are nonzero and \(f(H)\ne0\).

Over \(\mathcal B^0\) take \eqref{normeq} in the affine chart \(u=1\) of coordinates \([z:u]\) on \(\PP^{p^2}\). The resulting variety is smooth and geometrically integral, by the product description after splitting \(\Delta\). Its fiber over \(s\) at the generic point of \(C\) is \(V_s^\circ\). Take its closure in
\[
                      C\times\A^1\times B\times\PP^{p^2},
\]
and a projective resolution that is an isomorphism over the original smooth open \cite{Hir}. On the inverse image of \(\mathcal B^0\) the identity
\begin{equation}\label{closed}
                       \Nrd(z)=u^p f(H)
\end{equation}
holds by density. All projections are retained.

The projection to \(\A^1\) is projective and dominant. Its generic fiber is regular by localization, hence smooth in characteristic zero. It is geometrically integral since it contains the dense open just described over \(\Q(s)\), geometrically integral by the same product description. Shrinking the parameter line to a nonempty open \(U\) gives a smooth projective family \(\X\to U\) with geometrically integral fibers, by openness of smoothness, properness and openness of geometric integrality in this flat proper family.

For \(s\in U(\Q)\), the open \(V_s^\circ\) is nonempty, so \(X_s\) dominates \(C\). The generic fiber \(V\) of \(X_s\to C\) is integral and regular by localization, hence smooth over \(K\). Its dense geometrically integral open \(V_s^\circ\) gives geometric integrality. Thus \(\dim X_s=\dim V+1=p^2+D\), and the parameter adds one further dimension to \(\X\). We do not need smoothness of \(X_s\to C\) at every closed fiber.

Suppose \(p\nmid[L:\Q]\). Every \(L(C)\)-point of \(V\) projects to the open of \(B_K\) where \eqref{closed} holds, by the denominator check and Proposition~\ref{criterion}(i). If \(u=0\), then \(\Nrd(z)=0\) with \(z\ne0\), contradicting \eqref{min}. Dividing by \(u\) gives a solution of \eqref{normeq}. Conversely every solution on \(V_s^\circ\) survives. This proves that compactification preserves the criterion and density for the chosen codes.

\subsection{Local solubility without a global witness}

We now fix any remaining rational parameter. It suffices to work over \(\Q_v(C)\) and over completions of \(K\). The former embed in the corresponding fields after extending constants. A nontrivial absolute value on a finite extension restricts nontrivially to the smaller field, and the corresponding completions are nested.

\hd{Nontrivial restriction to the constants}
If the absolute value on \(K\) is nontrivial on \(\Q\), the completion contains the corresponding \(\Q_v\). At places where \(\Delta\) splits use the base point \((O,\ldots,O,0)\), for which \(f(H)\ne0\) in \(K\), and solve the determinant equation. At \(r_i\) set \(Z_i=O\) for all elliptic coordinates and take a constant \(\xi\) with \(\xi^p=\delta\) in \(\Q_{r_i}\). The projective readings are all zero, all denominators are nonzero and \(h(\xi)=0\). Thus \(f=1\). These same constructions work in \(\Q_v(C)\). They do not require that a completion of \(K\) contain \(\Q_v(C)\).

\hd{Trivial restriction to the constants}
Such an absolute value comes from a closed point \(Q\) of \(C\), by properness and regularity of the curve. Its residue field \(F=\kappa(Q)\) is a number field. If \(\Delta_F\) splits, it also splits over the completion and we proceed as above. Otherwise \(A\) has no \(p\)-th root in \(F\). Indeed a root would force every local degree of \(F\) above each \(r_i\) to be divisible by \(p\), by irreducibility over \(\Q_{r_i}\), splitting \(\Delta_F\).

First suppose \(Q\) is unmarked. Take all \(Z_i=O\), so the projective readings are identically zero, even at a zero or pole of a \(\tau_j\). All \(\lambda_j\) are integral at \(Q\), including when \(x\) has a pole. Also \(P\) is integral. As a rational function of the residual \(\xi\), the reduction of \(f(H)\) is nonzero. At a geometric root of \(\xi^p=\delta\) it has value one. Indeed the only varying denominator block is \([\xi:1]\), with form \(\xi^p-A\). Choose a rational \(\xi\) avoiding the finitely many exceptional values. The right hand side is a unit.

At \(Q_j\) only its own row matters, since the other summands in \eqref{record} reduce to zero. Choose rational slopes solving that row and a finite rational root value if needed, as in Section~\ref{curve}. Over \(\Q((\tau_j))\) choose points of the elliptic formal group with \(r_E(Z_i)\) equal to the selected slope times \(\tau_j\). Thus \(H\) vanishes there and \(f(H)\) is a unit with residue one. In both cases the horizontal norm observation after Lemma~\ref{hasse} supplies a point. By properness a point over the completed field also specializes to an \(F\)-point on the closed fiber of \(X_s\to C\).

\begin{proof}[Conclusion of the proofs of Theorems~\ref{main} and~\ref{all}]
Choose any surviving integer code of the given list. Infinitely many were reserved. The preceding arguments prove \eqref{tuple}, including the local assertions. For \(D=2\), \(b=1\) take the list \(\Q(\sqrt d)\) for \(d\in S\), obtaining \eqref{profile} with \(p=3\) and \(q=1\). For directed unions a point or finitely many embeddings descend to one stage. A dense set of rational points remains dense under field extension, as can be seen on affine charts by expanding coefficients in a basis over the smaller field.
\end{proof}

\section{Further consequences}\label{consequences}

\subsection{The rational function field}

\begin{corollary}\label{weil}
Fix \(D\ge2\). For smooth projective geometrically integral varieties over \(\Q(t)\) with points over every completion of \(\Q(t)\) and over every \(\Q_v(t)\), the sets
\[
 \{L:[L:\Q]\le D,\ Y(L(t))\ne\varnothing\}
\]
are precisely the c.e.\ upward closed sets in that domain. For the varieties constructed here these local tests also succeed after every finite extension of the constants.
\end{corollary}
\begin{proof}
For the necessary conditions use the search in Corollary~\ref{classification}. Conversely take \(V\) from Theorem~\ref{all} with \(b=1\). Choose a nonconstant \(t\in\Q(C)\) and take
\[
                      Y=\Res_{\Q(C)/\Q(t)}V .
\]
The extension is finite separable. The Weil restriction exists for projective varieties \cite[Section~7.6]{BLR}. Over a separable closure it is a product of conjugates, hence smooth and geometrically integral. The external tensor product of conjugate ample line bundles descends by permutation of factors, proving projectivity. Its dimension is \([\Q(C):\Q(t)]\dim V\).

For any field extension \(M/\Q\), the tensor product
\[
                    K\otimes_{\Q(t)}M(t)
\]
is a localization of \(K\otimes_\Q M\), a domain by geometric integrality of \(C\). It is finite-dimensional over \(M(t)\), hence a field, necessarily \(M(C)\). Taking \(M=L\) and \(M=L_v\) gives \(Y(L(t))=V(L(C))\) and the analogous identification after completing the constants. Over a completion of \(L(t)\) the finite separable algebra obtained from \(L(C)\) is the product of the completions above it, each of which admits a point of \(V\). This proves the local assertions.
\end{proof}

\subsection{How large must a section be?}

\begin{corollary}\label{height}
There is one morphism \(X_s\to C\) as in Theorem~\ref{main} such that for any fixed ample line bundle \(\mathcal A\) on \(X_s\), no total computable function of \(|d|\) bounds the minimum of \(\deg \sigma^*\mathcal A\) over sections \(\sigma\) defined over \(\Q(\sqrt d)\) for all \(d\in\mathcal D\) admitting a section.
\end{corollary}
\begin{proof}
Use the c.e.-complete set \(S\) of primes described after Theorem~\ref{main}. We adapt the degree argument in \cite[Section~12]{Quot} to varying quadratic fields and a fixed curve. Here \(q=1\), and the model carries a morphism \(\rho:X_s\to E\). By the construction of the compactification every section gives an actual solution of the norm equation, including all integer tests. For a degree-one line bundle \(\mathcal M=\OO_E(O)\), choose a positive integer \(c_0\) such that \(\mathcal A^{\otimes c_0}\otimes\rho^*\mathcal M^{-1}\) is ample. Then
\[
        \deg(\rho\sigma)^*\mathcal M\le c_0\deg\sigma^*\mathcal A .
\]
Write \(\rho\sigma=\sum_i[n_i]\psi_i\), with the spare projection included. The translation is zero by reduction at a mark. After embedding the field of definition into \(\C\), take a nonzero invariant differential \(\omega\) on \(E\). Using the usual area norm on differentials on each complex curve gives
\[
 \deg(\rho\sigma)^*\mathcal M
     =\frac{\left\|\sum_i n_i\psi_i^*\omega\right\|_{C}^2}
             {\|\omega\|_{E}^2}.
\]
This follows by additivity of invariant differentials under the group law and the degree formula for integration, including the zero value for a constant map. The quadratic form is positive semidefinite with rational matrix by polarization of its integral values. A nonzero kernel would therefore contain a nonzero integral vector giving a constant map, contrary to Lemma~\ref{tangents}.

Hence the sum of the squares of the coefficients is bounded by a fixed integer multiple of \(\deg\sigma^*\mathcal A\). This integer is independent of \(d\). It need not be recovered effectively from the construction, since one fixed value could be built into a decision algorithm if a computable bound existed. Search the resulting finite box for witnesses to the affine and root tests, factoring the univariate polynomials over \(\Q(\sqrt d)\). Every \(d\in S\) must have such witnesses, and by sufficiency any such witnesses imply a section. This would decide \(S\), a contradiction.
\end{proof}

\subsection{Root tests of arbitrary fixed degree}

The dimension in Theorem~\ref{main} also suffices for some tests involving fields of much larger degree. For example, one can ask whether \(L\) contains a fourth root of at least one integer on a given list. There is a small issue for more general polynomials. A test might fail over \(\Q\) for \emph{every} input, whereas we need each individual row to have a rational solution.

\begin{corollary}\label{roots}
Fix \(b\ge1\) polynomials \(G_i(T,Z)\in\Z[T,Z]\), monic of positive degree in \(Z\). There is a family as in Theorem~\ref{main} realizing every c.e.\ list \(W\subseteq\Z^b\), with the right side of \eqref{profile} replaced by
\[
     \exists (t_1,\ldots,t_b)\in W\quad
     \text{each } G_i(t_i,Z) \text{ has a root in } L .
\]
The global domain, dimensions, density and local conclusions are unchanged.
\end{corollary}
\begin{proof}
Use the universal enumeration of the tuples and Proposition~\ref{arith}. For \(G=G_i\) of \(Z\)-degree \(d\), impose at two separate marks the root tests for
\[
         G_c(T,Z)=(T-c)^d G\bigl(T,Z/(T-c)\bigr),
         \qquad c=0,1,
\]
with the same integer reading \(T=t_i\). Expanding gives integral polynomials monic in \(Z\). At \(T=c\) the corresponding polynomial is \(Z^d\), so each row separately has a rational solution. For a common \(T\), at least one multiplier is nonzero. Its test recovers a root of \(G(T,Z)\). Conversely such a root gives both scaled roots, which are algebraic integers. Thus the two rows impose exactly the required condition and have the individual solutions used in Section~\ref{construction}. All remaining steps apply with \(q=1\) and \(p=3\).
\end{proof}

\subsection{Limits of the construction}

The dimension bound in Theorem~\ref{main} concerns the generic fiber over the constructed curve. We make no minimality claim for that bound. Corollary~\ref{weil} removes the choice of base curve at the cost of increasing dimension. 

There is also a specific reason for the restriction \(p\nmid[L:\Q]\) in \eqref{tuple}. Let \(L_0=\Q(\sqrt[p]{\delta})\), of degree \(p\) by Eisenstein. Every member used in this construction admits a section over \(L_0\), even for the empty list. Indeed take the elliptic coordinates equal to \(O\) and \(\xi=\sqrt[p]{\delta}\). The blocks other than the root block have rational coordinates, and the root denominator is \(\delta-A\ne0\). Then \(h(\xi)=0\), \(f(H)=1\), and the identity element solves the norm equation. Thus one cannot simply drop the degree condition for these varieties.

\Needspace{15\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\medskip
\begingroup
\setlength{\bibsep}{3pt}

\endgroup
\end{document}